\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=29mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,booktabs,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{184953}
\hypersetup{colorlinks=true,allcolors=ink,pdftitle={Recovering filters from finite-index language classes},pdfauthor={PeiFeng Zeng}}
\newcommand{\R}{\mathcal R}
\newcommand{\T}{\mathcal T}
\newcommand{\Reg}{\mathrm{Reg}}
\newcommand{\N}{\mathbb N}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\contributor}{PeiFeng Zeng}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Recovering filters from finite-index\\[4pt]language classes\par}
\medskip{\large\contributor\par}
\smallskip{\small Hunan University of Technology, Zhuzhou, Hunan, China\\
\href{https://orcid.org/0009-0005-4672-9619}{ORCID: 0009-0005-4672-9619}\quad
28 December 2026\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}
\begin{abstract}
For a left-quotient closed semifilter $L$ on a finite alphabet, let $\R_L$
consist of the languages with finitely many left quotients when two
quotients are identified if their agreement set belongs to $L$.
We prove that $\R_L\subseteq\R_K$ if and only if $L\subseteq\R_K$.
For ordinary filters we recover the largest filter defining $\R_L$ by two
membership tests: a language $A$ belongs to this filter precisely when
both $A$ and $A\cup H$ belong to $\R_L$, where $H$ consists of the words
for which $\lfloor\sqrt{2}\,|w|\rfloor$ is even. We characterize all
length-based languages that can replace $H$. The criterion is a uniform
bound on monochromatic runs for each fixed positive step, and necessity
already follows over a unary alphabet.
\end{abstract}

\section{The comparison problem}\label{sec:setup}
The usual test for equality of two left quotients asks whether they give
the same answer on every continuation. Prodinger~\cite{prod} allows the
set of continuations on which they agree to be a member of a filter.
Changing this filter can change the congruence without changing the class
of languages for which it has finite index. How much of the filter can
one recover from that class?

Let $X$ be a finite alphabet, $M=X^*$, and $\varepsilon$ the empty word.
For $u\in M$ and languages $A,B\subseteq M$, put
\[
 D_u A=\{z:uz\in A\},\qquad A*B=\{z:z\in A\iff z\in B\}.
\]
By a \emph{semifilter} we mean a family $L\subseteq\mathcal P(M)$
containing $M$ and closed under $*$ and all $D_u$. This incorporates
the left-divisibility condition of Guo and Wang~\cite{gw}.
An \emph{ordinary filter} is also closed under supersets and finite
intersections. We allow the improper filter. Write
\[
 A\equiv_L B\iff A*B\in L,\qquad
 u\mathrel{R(T,L)}v\iff D_uT\equiv_L D_vT.
\]
Let $\R_L=\{T\subseteq M:|M/R(T,L)|<\infty\}$. For $I=\{M\}$,
the relation is Nerode equivalence, so $\R_I=\Reg$, the regular languages.

Questions 2 and 3 of~\cite[p.~62]{gw} ask when $\R_L=\Reg$ and when
$\R_L=\R_K$, respectively. We give criteria for both, without assuming
that the filters have effective presentations. For context, see the
survey~\cite{survey}, in particular its Theorem~3.4 on suffix codes.
See also Wang~\cite{wang} on generalized principal right congruences.
Our focus is on direct proofs and on recovering the largest ordinary
filter by a fixed pair of tests. We make no claim of historical priority.

\newpage
\section{Comparing semifilters}\label{sec:semi}
Complementation identifies $(\mathcal P(M),*)$ with the group of sets
under symmetric difference. Thus $M$ is the identity, every element is
its own inverse, and $L$ is a subgroup. Write $[A]_L$ for the coset of
$A$. The identities $D_{uv}=D_vD_u$ and $D_u(A*B)=D_uA*D_uB$ show that
each $D_u$ acts on the quotient group. In particular, $R(T,L)$ is a
right congruence and its index is the size of the orbit of $[T]_L$.

\begin{theorem}[Transfer]\label{thm:transfer}
For any two semifilters $L,K$ on $X^*$,
\begin{equation}\label{eq:transfer}
 \R_L\subseteq\R_K\quad\Longleftrightarrow\quad L\subseteq\R_K.
\end{equation}
\end{theorem}
\begin{proof}
If $A\in L$, then all $D_uA$ belong to $L$ and represent the identity
modulo $L$. Hence $L\subseteq\R_L$, proving necessity.

Conversely, suppose $L\subseteq\R_K$ and let $T\in\R_L$. Choose a finite
set $Q$ of left quotients of $T$, one for each class modulo $L$, using
$T$ itself for the initial class. For $P\in Q$ and $a\in X$, let
$\delta(P,a)\in Q$ represent $D_aP$. The transition error satisfies
\[
 E_{P,a}:=(D_aP)*\delta(P,a)\in L,\qquad
 D_aP=\delta(P,a)*E_{P,a}.
\]
Each $E_{P,a}$ has a finite orbit modulo $K$. As both $Q$ and $X$ are
finite, so is the union of these orbits:
\[
 G=\{[D_uE_{P,a}]_K:u\in M,\ P\in Q,\ a\in X\}.
\]
The subgroup $V$ generated by $G$ has at most $2^{|G|}$ elements, since
repeated factors cancel in pairs. Including the translates of the errors
is essential: later letters act on earlier errors.

For every $P\in Q$ and $w\in M$, the class $[D_wP]_K$ lies in
$[B]_K*V$ for some $B\in Q$. This holds for $w=\varepsilon$ with $B=P$.
If $w=au$, use
\[
 [D_{au}P]_K=[D_u\delta(P,a)]_K*[D_uE_{P,a}]_K.
\]
The induction hypothesis applies to the first factor and the second
belongs to $G$. Taking $P=T$ bounds the index of $R(T,K)$ by
$|Q|2^{|G|}$, as required.
\end{proof}

\begin{corollary}\label{cor:semi}
The family $\R_L$ is the greatest semifilter defining the class $\R_L$.
Moreover, $\R_L=\Reg$ if and only if every member of $L$ is regular.
\end{corollary}
\begin{proof}
Left quotients restrict orbits, and the orbit of a product under $*$ is
an image of a subset of the product of the two orbits. Hence $\R_L$ is a
semifilter. By~\eqref{eq:transfer}, $\R_{\R_L}\subseteq\R_L$; the reverse
inclusion follows from the first sentence of the proof above. If
$\R_K=\R_L$, then $K\subseteq\R_K=\R_L$. Finally $I\subseteq L$ implies
$\Reg\subseteq\R_L$, and~\eqref{eq:transfer} with $K=I$ gives the claim.
\end{proof}

\paragraph{A criterion without auxiliary classes.}
For semifilters let $C(L,K)$ mean that each $A\in L$ belongs to some
finite $F\subseteq L$ satisfying
\[
  \forall P\in F\ \forall a\in X\ \exists P'\in F:\quad (D_aP)*P'\in K.
\]
Then $C(L,K)\iff L\subseteq\R_K$. Indeed, if $A\in L\cap\R_K$, choose
representatives among its left quotients modulo $K$, including $A$ itself.
Conversely, following the displayed transitions from $A$ covers every
quotient of $A$ modulo $K$, since $D_a$ preserves equivalence. Thus
$\R_L=\R_K$ exactly when both $C(L,K)$ and $C(K,L)$ hold. The finite set
may depend on $A$; no effective presentation of either family is assumed.

\newpage
\section{A test using two languages}\label{sec:test}
For an ordinary filter $L$ define its \emph{tail family} by
\[
 \T(L)=\{A\subseteq M:\exists n\in\N\ \forall u\in M,\quad
    |u|\ge n\ \Longrightarrow\ D_uA\in L\}.
\]
Here $0\in\N$. It suffices to check $|u|=n$, by closure under left
quotients. Every superset of $A\in\T(L)$ likewise belongs to $\T(L)$.
In particular, all such supersets lie in $\R_L$: their long left quotients
represent the identity, and there are only finitely many short words.

For a coloring $c:\N\to\{0,1\}$ write $H_c=\{w:c(|w|)=1\}$. Consider
the following condition, with a bound depending on the step but not on
the starting point:
\begin{equation}\tag{U}\label{eq:uniform}
 \forall d\ge1\ \exists b\in\N\ \forall n\in\N\ \exists k\le b:
 \quad c(n+kd)\ne c(n).
\end{equation}

\begin{theorem}[Two-language test]\label{thm:two}
Suppose $c$ satisfies~\eqref{eq:uniform}. For every ordinary filter $L$
and every language $A$, the following are equivalent:
\begin{enumerate}
 \setlength{\itemsep}{1pt}
 \item $A\in\T(L)$;
 \item every $B$ with $A\subseteq B\subseteq M$ belongs to $\R_L$;
 \item both $A$ and $A\cup H_c$ belong to $\R_L$.
\end{enumerate}
\end{theorem}
\begin{proof}
Only (3)$\Rightarrow$(1) remains. Set $B=A\cup H_c$. There are finitely
many reachable pairs $([D_uA]_L,[D_uB]_L)$, say $N$. Given a word $w$
of length at least $N$, two of its prefixes give the same pair. Write
$w=uvt$, with $|v|>0$, so that $u$ and $uv$ give this same pair. Right
stability implies that $uv^k$ gives the pair of $u$ for every $k\ge0$.

Choose $b$ for $d=|v|$ in~\eqref{eq:uniform}. Each agreement set below
belongs to $L$, so their finite intersection does too:
\[
 S=\bigcap_{k=0}^{b}\bigl((D_u A*D_{uv^k} A)\cap(D_u B*D_{uv^k} B)\bigr).
\]
If $z\in S$ and $uz\notin A$, then $uv^kz\notin A$ for every $0\le k\le b$.
Thus membership of $uv^kz$ in $B$ is determined by its length color.
The agreements for $B$ force this color to be constant on
\[
 |u|+|z|,\ |u|+|z|+d,\ \ldots,\ |u|+|z|+bd,
\]
contrary to~\eqref{eq:uniform}. Hence $S\subseteq D_uA$, so $D_uA\in L$
and $D_wA=D_{vt}D_uA\in L$. The same threshold $N$ works for every $w$.
\end{proof}

The uniformity in~\eqref{eq:uniform} is what permits a finite intersection
before the continuation $z$ is known. An ordinary filter need not be
closed under countable intersections.

\begin{remark}
The proof also gives a depth bound. If $R(A,L)$ and $R(A\cup H_c,L)$
have indices $p$ and $q$, respectively, then the number of reachable
pairs is at most $pq$. Consequently $D_wA\in L$ for every $|w|\ge pq$.
The size of the finite intersection may depend on the loop that is found,
but the depth does not depend on the bounds in~\eqref{eq:uniform}.
\end{remark}
\newpage
\section{Exactly which length tests work?}\label{sec:sharp}
\begin{lemma}\label{lem:beatty}
The coloring $c(n)=1$ if $\lfloor n\sqrt{2}\rfloor$ is even, and $c(n)=0$
otherwise, satisfies~\eqref{eq:uniform}.
\end{lemma}
\begin{proof}
Fix $d\ge1$, put $x=d\sqrt{2}$, and let $e$ be the unique even integer
among $\lfloor x\rfloor$ and $\lfloor x\rfloor+1$. Since $x$ is irrational,
we can take $b=\lceil1/|x-e|\rceil$. For any $y\in\mathbb R$ the successive
increments of $\lfloor y+kx\rfloor$ are among these two integers. If the
parity stays constant for $0\le k\le b$, each increment must equal $e$.
Consequently $\lfloor y+bx\rfloor-\lfloor y\rfloor=be$. Subtracting the
two fractional parts gives $b|x-e|<1$, a contradiction. Set $y=n\sqrt{2}$.
\end{proof}

\begin{theorem}[Necessity on one letter]\label{thm:sharp}
For a binary coloring $c$, condition~\eqref{eq:uniform} is equivalent to
the validity of the two-language test for every ordinary filter and
every language over every finite alphabet. It suffices to require the
implication (3)$\Rightarrow$(1) of Theorem~\ref{thm:two} over $X=\{a\}$.
\end{theorem}
\begin{proof}
Sufficiency follows from Theorem~\ref{thm:two}. Suppose~\eqref{eq:uniform}
fails at step $d>0$. There are arbitrarily long constant runs of step $d$.
By the pigeonhole principle, some starting residue $r$ modulo $d$ occurs
for unbounded run lengths. Thus for each $j\in\N$ we may choose $n_j$ with
\[
 n_j\equiv r\pmod d,\qquad c(n_j+kd)=c(n_j)\quad(0\le k\le j).
\]
On the unary monoid define the following family, where the threshold
in $j$ may depend on the offset $t$:
\[
 L=\{S:\ \forall t\in\N\ \exists J\in\N\ \forall j\ge J,\ a^{n_j+t}\in S\}.
\]
It contains $M$, is upward closed, and is closed under intersections by
taking the larger threshold for each offset. A left quotient by $a^p$
replaces $t$ by $p+t$, so $L$ is an ordinary filter.

Put $A=\{a^m:m\not\equiv r\pmod d\}$ and $B=A\cup H_c$. For fixed
$s\ge0$, membership of $a^{n_j+s}$ in $A$ is exactly $d\nmid s$.
Membership in $B$ is eventually given by $(d\nmid s)\lor(c(n_j)=1)$: when
$s=kd$, take $j\ge k$. Hence if $p\equiv q\pmod d$, then for each fixed
$t$ the offsets $p+t$ and $q+t$ eventually give identical answers for
both languages. By definition of $L$, $a^p$ and $a^q$ are congruent for
both. Thus $A,B\in\R_L$, with indices at most $d$.

For every multiple $p$ of $d$, however, $D_{a^p}A$ misses every $a^{n_j}$.
The offset $t=0$ witnesses $D_{a^p}A\notin L$. Such $p$ are unbounded,
so $A\notin\T(L)$. This contradicts the unary implication.
\end{proof}

\begin{example}[Why aperiodicity alone does not suffice]
Let $c(n)$ indicate the positive powers of two. The coloring is not
eventually periodic, since its ones recur with unbounded gaps. It fails
\eqref{eq:uniform} already for $d=1$. In the construction above take
$n_j=2^{j+1}+1$. There are no powers of two from $n_j$ through $n_j+j$.
Here $A=\varnothing$, and both $A$ and $H_c$ have index one modulo $L$:
for each fixed offset, the sequence is eventually in the zero color.
Nevertheless $\varnothing\notin\T(L)$ because $L$ is proper.
\end{example}

\newpage
\section{Classification and examples}\label{sec:class}
\begin{theorem}\label{thm:ordinary}
For ordinary filters $L,K$,
\begin{align*}
 \R_L\subseteq\R_K &\iff L\subseteq\T(K),\\
 \R_L=\R_K &\iff \T(L)=\T(K).
\end{align*}
Moreover, $\T(L)$ is the greatest ordinary filter defining $\R_L$.
\end{theorem}
\begin{proof}
If $\R_L\subseteq\R_K$, then all supersets of $A\in L$ lie in $L$, hence
in $\R_K$. By Theorem~\ref{thm:two} and Lemma~\ref{lem:beatty},
$A\in\T(K)$. Conversely, $L\subseteq\T(K)\subseteq\R_K$ suffices
by Theorem~\ref{thm:transfer}. Equality of the two classes gives equality
of the tail families by condition (2) of Theorem~\ref{thm:two}. The converse
uses $L\subseteq\T(L)$ and $K\subseteq\T(K)$ in the inclusion criterion.

The family $\T(L)$ is upward closed and closed under intersections by
taking the larger depth. Closure under $D_v$ follows from $D_uD_v=D_{vu}$.
The inclusion criterion gives $\R_{\T(L)}\subseteq\R_L$, and $L\subseteq\T(L)$
gives the reverse inclusion. Every ordinary $K$ with $\R_K=\R_L$ is
contained in $\T(L)$, again by the inclusion criterion.
\end{proof}

\begin{corollary}\label{cor:reg}
For an ordinary filter $L$, $\R_L=\Reg$ if and only if every member of
$L$ has finite complement.
\end{corollary}
\begin{proof}
For $I=\{M\}$, membership of $A$ in $\T(I)$ means that $A$ contains
every sufficiently long word: apply the long quotients to $\varepsilon$
for one direction, and use $|uz|\ge|u|$ for the other. This is equivalent
to cofiniteness since $X$ is finite. Apply Theorem~\ref{thm:ordinary} with
$K=I$ and use $\R_I\subseteq\R_L$.
\end{proof}

\begin{corollary}[Principal filters]\label{cor:principal}
Let $S,T$ be left ideals of $M$, and $L_S=\{A:S\subseteq A\}$, with $L_T$
defined similarly. Then
\[
 \R_{L_S}\subseteq\R_{L_T}\quad\Longleftrightarrow\quad
 \exists n\in\N:\ X^n T\subseteq S.
\]
\end{corollary}
\begin{proof}
Stability under prefixing makes $L_S,L_T$ ordinary filters. Since $S$ is
the least member of $L_S$, it suffices that $S\in\T(L_T)$. At depth $n$
this says $T\subseteq D_uS$ for every $u$ of length $n$, as claimed.
\end{proof}

\begin{example}
Over $X=\{a,b\}$ let $S$ consist of the words containing $b$, and $T$
of the words containing a $b$ after their first letter. Both are left
ideals. Since $T\subseteq S$ and $XS\subseteq T$, the two classes agree,
even though $S\setminus T=\{ba^j:j\ge0\}$ is infinite.
\end{example}

\begin{example}[Regularity without cofiniteness]
On a nonempty alphabet, $\{M,\varnothing\}$ is a semifilter, but is not
upward closed. Its two members are regular, so it defines $\Reg$ by
Corollary~\ref{cor:semi}, although $\varnothing$ is not cofinite.
In contrast, among ordinary filters the greatest representative of
$\Reg$ is exactly the cofinite filter, by Corollary~\ref{cor:reg}.
\end{example}

\newpage
\section{Related arguments and verification}\label{sec:check}

\paragraph{Algebraic perspective.}
Theorem~\ref{thm:transfer} also fits a standard finite-presentation argument.
Regard languages under $*$ as a vector space $W$ over $\mathbb F_2$, with
the free algebra on $X$ acting through the letter quotients. Finite orbit
is equivalent to finite-dimensional cyclic span. The cyclic span of $T$
in $W/K$ maps onto its span in $W/(L+K)$. The latter is finite dimensional
if $T\in\R_L$, hence finitely presented by the one-vertex quiver case
of~\cite[Lemma~3.1(i)]{cb}. The kernel is therefore finitely generated.
It lies in the image of $L$ in $W/K$, where each element has finite orbit
if $L\subseteq\R_K$. Thus the kernel is finite dimensional as well.

\paragraph{Formalization.}
The accompanying Lean~4.36.0 source uses Mathlib v4.36.0. Words are lists,
and finite index is finiteness of the quotient by the stated relation.
In the namespace \code{Prodinger.Semi}, the principal declarations are:
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Result & Lean declarations \\\midrule
Transfer and finite witnesses & \code{transfer}, \code{question3}\\
Regularity criteria & \code{question2}, \code{question2_ordinary}\\
Recovery & \code{two_language_test}, \code{recovery}\\
Characterization of length tests & \code{color_tail}, \code{color_tail_converse}\\
Largest representatives & \code{greatest_semi}, \code{greatest_ordinary}\\
Ordinary and principal filters & \code{canonical_iff}, \code{principal_transfer}\\
\bottomrule\end{tabular}
\end{center}
\noindent The \href{https://github.com/AmiyaRabbit123/filter-recovery-lean/tree/221b26f5a7f8a5d3e7cbb78a03a71765ff365cc5}{Lean repository (commit \code{221b26f})}
contains the proofs in \code{Solution.lean}, separately licensed under Apache-2.0.
From the repository root, after fetching the pinned dependencies, run
\begin{center}\small\code{lake env lean -DwarningAsError=true Solution.lean}\end{center}
\noindent The 11 comparison statements in \code{Challenge.lean} are intentionally
unproved there. The local axiom audit for these 11 results in the solution
and six additional declarations found only \code{propext}, \code{Classical.choice}
and \code{Quot.sound}. The index
bounds, illustrative examples and alternative module argument are not
separate formal claims. Formal checks do not establish priority or verify
the interpretation of sources.

\paragraph{Contributions and review.}
PeiFeng Zeng supplied the problem collection and requested problem selection,
proof search and formal verification. OpenAI Codex agents selected the questions,
developed the arguments, wrote the Lean code, searched for references and drafted
the manuscript. The text is primarily AI-generated. As of this version, no part
of the contribution has been checked and understood by a human.

\end{document}